\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.65in,centering]{geometry}
\usepackage[hidelinks,pdfauthor={Jouni Helminen},
 pdftitle={Differential transcendence of the Borel transform of the square-lattice Ising susceptibility}]{hyperref}
\newtheorem{mainthm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\B}{\mathcal B}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\Gal}{Gal}
\begin{document}
\title[Borel transform of the Ising susceptibility]{Differential transcendence of the Borel transform\\
 of the square-lattice Ising susceptibility}
\author{Jouni Helminen}
\address{Independent Researcher, Finland}
\date{29 December 2026}
\thanks{The author used AI systems for assistance with the proofs,
 manuscript preparation and computational checks.}
\begin{abstract}
Let $Y$ be the exponential generating function of the high-temperature
coefficients of the reduced isotropic square-lattice Ising susceptibility
in the variable $s=\sinh(2J_{\rm Ising}\beta_{\rm phys})$.
We prove that $Y$ is differentially transcendental over $\C(z)$: for every
finite $r\ge0$, the functions $Y,Y',\ldots,Y^{(r)}$ are algebraically
independent over $\C(z)$. At the single first-quadrant fifth root
$\zeta=e^{2\pi\ii/5}$, every odd resonant particle sector $n=5a$
contributes a convergent local logarithm of order $h_n=(n^2-3)/2$ whose
entire Taylor multiplier lies in $a^{-1/2}F_0[[\delta]]$ for a single
finitely generated field $F_0\subset\C$ independent of $a$. We transfer
these logarithms to all asymptotic orders through every fixed centered
derivative via exact forward differences and a local contour estimate
for the smooth tail. Evaluating the polarized leading symbol of any
putative differential equation at distinct odd primes outside the finite
exceptional set of $F\cap\overline\Q$ isolates a unique minimal-sum-of-squares
tuple in its square class and yields a contradiction.
\end{abstract}
\maketitle

\section{Differential transcendence of the Borel transform}

In the high-temperature phase at zero field, let $X(s)=\chi_+(s)/\beta_{\rm phys}$
be the reduced susceptibility. We write
\[
 X(s)=\sum_{\nu\ge0}a_\nu s^\nu,\qquad
 Y(z)=\B X(z)=\sum_{\nu\ge0}a_\nu\frac{z^\nu}{\nu!},\qquad
 D=\frac{\mathrm d}{\mathrm dz}.
\]
We take the odd form-factor sum \eqref{sector} below as the analytic
definition of $X$. In particular $X(0)=1$.

\begin{mainthm}\label{main}
For every integer $r\ge0$, the functions $Y,DY,\ldots,D^rY$ are
algebraically independent over $\C(z)$. Equivalently, $Y$ is
differentially transcendental over $\C(z)$.
\end{mainthm}

Nickel \cite{N1,N2} identified families of singularities of individual
particle integrals and their accumulation on the unit circle. Orrick,
Nickel, Guttmann and Perk \cite{O} developed both the integral
description and a method for computing long series. The linear
differential operators of individual contributions have considerable
structure, as illustrated by the analyses of Bostan and collaborators
\cite{B1,B2}. For the full ordinary sum the natural-boundary theorem of
\cite{H} implies non-D-finiteness, since a linear equation with
polynomial coefficients has only finitely many finite singular points.
This linear obstruction passes immediately to $Y$: polynomial-coefficient
recurrences for $a_\nu$ and for $a_\nu/\nu!$ transform into one another
by clearing finite products of consecutive integers, as in \cite{KW}.
For nonlinear equations the obstacle is multiplication, because factorial
division changes ordinary Cauchy convolution into binomial convolution.

Leading-order ray asymptotics at varying roots of unity already exclude
relations of order at most two and relations of total degree at most two,
but they stall at degree three and order three because every single-exponent
model $y=Ce^{\lambda z}z^{-\beta}$ satisfies $(zy'/y)''=0$
(Remark~\ref{cubic-rem}). Our proof bypasses this obstruction on a
\emph{single} fixed prime-order ray by exploiting the infinitely many
resonant multiples $n=pa$ ($a\ge1$ odd) at that same boundary point.
A self-adjoint Morse coordinate change and Wick's theorem on spheres show
that the entire logarithmic multiplier of sector $pa$ carries the exact
arithmetic factor $a^{-1/2}$ over a single finitely generated field $F_0$
independent of $a$. Transferring the logarithms to all orders yields a
formal ray expansion whose polarized leading symbol can be evaluated at
distinct odd primes $q_1,\ldots,q_d$ simultaneously, where the square
class $(q_1\cdots q_d)^{-1/2}$ isolates the chosen tuple uniquely by a
minimal-sum-of-squares inequality.

\subsection{The all-orders ray expansion}
Fix once and for all the first-quadrant fifth root
\[
 p=5,\qquad \alpha=\frac{2\pi}{5},\qquad \zeta=e^{\ii\alpha},\qquad
 \lambda=\zeta^{-1}.
\]
(Any other first-quadrant prime root $p\ge5$ works in the same way.)
For odd integers $a\ge1$, put
\[
 n=pa,\quad h_n=\frac{n^2-3}{2},\quad
 B_a=h_{pa}+1=\frac{p^2a^2-1}{2},\quad
 E=D-\lambda,\quad (B)_j=\prod_{v=0}^{j-1}(B+v),
\]
with the empty product equal to one. Along the single ray $z=\rho\zeta$
we let $\rho\to+\infty$. Recall $b(s)=(1-s^4)^{1/4}/s$, with the fourth
root positive on $(0,1)$ and analytically continued to $\zeta$ from the
disk.

\begin{prop}[All-orders centered transfer]\label{transfer}
Let $F_0=\Q(\ii,\zeta,\pi,b(\zeta),\sqrt p)\subset\C$. There exist
constants $c_a\in F_0^\times$ and $c_{a,j,k}\in F_0$ ($a\ge1$ odd,
$j\ge0$, $k\ge1$) such that along $z=\rho\zeta$ ($\rho\to+\infty$),
for every fixed $j\ge0$ and every integer $N\ge B_1+j$,
\begin{equation}\label{ray-trunc}
 e^{-\lambda z}E^jY(z)
 =\sum_{n=B_1+j}^N \alpha_{j,n}\,z^{-n}+O_{j,N}(\rho^{-N-1}),
\end{equation}
where each coefficient is the finite sum
\begin{equation}\label{ray-coeff}
 \alpha_{j,n}=\sum_{\substack{a\ge1\ {\rm odd}\\ B_a+j\le n}}
 \frac{1}{\sqrt a}\,c_{a,j,n-B_a-j},
 \qquad c_{a,j,0}=c_a(-1)^j(B_a)_j .
\end{equation}
Equivalently, $e^{-\lambda z}E^jY(z)$ admits the coefficientwise
asymptotic expansion
\begin{equation}\label{ray-all}
 e^{-\lambda z}E^jY(z)
 \sim\sum_{\substack{a\ge1\\ a\ {\rm odd}}}
 \frac{1}{\sqrt a}\,z^{-B_a-j}
 \left[c_a(-1)^j(B_a)_j+\sum_{k\ge1}c_{a,j,k}z^{-k}\right].
\end{equation}
\end{prop}

We first deduce Theorem~\ref{main} from Proposition~\ref{transfer} by
square-class separation, then prove Proposition~\ref{transfer} in
Section~\ref{local} from a local logarithmic decomposition with
controlled arithmetic, and finally establish that decomposition from the
form-factor integrals in Sections~\ref{disk}--\ref{germ}.

\section{Separation by square classes}

\begin{lem}[Square classes over a finitely generated field]\label{multiquad}
Let $F\subset\C$ be a finitely generated field extension of $\Q$.
\begin{enumerate}
\item[(a)] The relative algebraic closure $K=F\cap\overline\Q$ is a
finite extension of $\Q$.
\item[(b)] For any $D_1,\ldots,D_t\in\Z_{>0}$ representing pairwise
distinct classes in $F^\times/F^{\times2}$, the square roots
$\sqrt{D_1},\ldots,\sqrt{D_t}$ are linearly independent over $F$.
\item[(c)] The kernel $V=\ker(\Q^\times/\Q^{\times2}\to F^\times/F^{\times2})$
is finite. In particular, only finitely many primes divide the squarefree
positive integer representatives of elements of $V$.
\end{enumerate}
\end{lem}
\begin{proof}
(a) Let $\{t_1,\ldots,t_s\}$ be a transcendence basis of $F/\Q$. Then $F$
is a finite extension of $\Q(t_1,\ldots,t_s)$. Any $\Q$-linearly
independent elements of $K$ remain $\Q(t_1,\ldots,t_s)$-linearly
independent: clearing denominators in $\Q[t_1,\ldots,t_s]$ and extracting
the coefficient of each monomial in $t_1,\ldots,t_s$ produces a
$\Q$-linear relation. Hence
\[
 [K:\Q]=[K(t_1,\ldots,t_s):\Q(t_1,\ldots,t_s)]\le[F:\Q(t_1,\ldots,t_s)]<\infty.
\]

(b) Let $G\le F^\times/F^{\times2}$ be the finite subgroup generated by
the classes $[D_1],\ldots,[D_t]$, and let $[g_1],\ldots,[g_k]$ be an
$\mathbb F_2$-basis of $G$ ($g_i\in\Z_{>0}$). Set
$L_r=F(\sqrt{g_1},\ldots,\sqrt{g_r})$ and $g_I=\prod_{i\in I}g_i$ for
$I\subseteq\{1,\ldots,r\}$. We show by induction on $r$ that
$[L_r:F]=2^r$ with $F$-basis $\{\sqrt{g_I}:I\subseteq\{1,\ldots,r\}\}$.
The case $r=0$ is immediate. Assuming the claim for $r-1$, the extension
$L_{r-1}/F$ is Galois with group $(\Z/2\Z)^{r-1}$; each $\sigma\in\Gal(L_{r-1}/F)$
acts on $\sqrt{g_I}$ by a sign character $\chi_I(\sigma)\in\{\pm1\}$,
and the $2^{r-1}$ subsets $I$ exhaust all characters of $\Gal(L_{r-1}/F)$.
If $\sqrt{g_r}\in L_{r-1}$, then $\sigma(\sqrt{g_r})=\chi(\sigma)\sqrt{g_r}$
for some character $\chi=\chi_I$, so $\sqrt{g_r}/\sqrt{g_I}$ is fixed by
$\Gal(L_{r-1}/F)$ and lies in $F^\times$. Thus $g_r g_I^{-1}\in F^{\times2}$,
contradicting $\mathbb F_2$-independence of $[g_1],\ldots,[g_r]$. Hence
$[L_r:L_{r-1}]=2$ and the induction closes. Each $\sqrt{D_s}$ is a
nonzero $F$-multiple of a unique $\sqrt{g_{I_s}}$ with distinct $I_s$,
so $\sqrt{D_1},\ldots,\sqrt{D_t}$ are linearly independent over $F$.

(c) For $m\in\Q_{>0}$, if $m=x^2$ with $x\in F$, then $x\in F\cap\overline\Q=K$,
so $V$ coincides with $\ker(\Q^\times/\Q^{\times2}\to K^\times/K^{\times2})$.
If positive integers $g_1,\ldots,g_k$ represent $\mathbb F_2$-independent classes
in $V$, then $\Q(\sqrt{g_1},\ldots,\sqrt{g_k})\subseteq K$. By part~(b) applied over $\Q$,
\[
 2^k=[\Q(\sqrt{g_1},\ldots,\sqrt{g_k}):\Q]\le[K:\Q]<\infty.
\]
Hence $V$ is finite, and so is the set of primes dividing the squarefree
positive integer representatives of its classes.
\end{proof}

\begin{lem}[Minimal sum of squares]\label{minsq}
Let $q_1,\ldots,q_d$ be distinct odd primes and let $a_1,\ldots,a_d$ be
positive integers such that each $q_i$ divides $\prod_{j=1}^d a_j$. Then
\begin{equation}\label{ineq}
 \sum_{j=1}^d a_j^2\ge\sum_{i=1}^d q_i^2,
\end{equation}
with equality if and only if $(a_1,\ldots,a_d)$ is a permutation of
$(q_1,\ldots,q_d)$.
\end{lem}
\begin{proof}
Assign each $q_i$ to one index $j(i)\in\{1,\ldots,d\}$ with
$q_i\mid a_{j(i)}$, and put $I_j=\{i:j(i)=j\}$. Since the primes in $I_j$
are pairwise distinct and each divides $a_j$, we have
$a_j\ge\prod_{i\in I_j}q_i$. We compare $a_j^2$ with
$\sum_{i\in I_j}q_i^2$ according to $|I_j|$:
\begin{itemize}
\item If $|I_j|=0$, then $a_j^2\ge1>0=\sum_{i\in I_j}q_i^2$.
\item If $|I_j|=1$, say $I_j=\{i\}$, then $a_j^2\ge q_i^2$, with equality
if and only if $a_j=q_i$.
\item If $|I_j|=k\ge2$, write $y_s=q_{i_s}^2\ge9$ for the squares of
the primes in $I_j$. For $k=2$,
$y_1y_2-y_1-y_2=(y_1-1)(y_2-1)-1\ge63>0$. Inductively for $k\ge3$,
$y_1\cdots y_k>(y_1+\cdots+y_{k-1})y_k>(y_1+\cdots+y_{k-1})+y_k$
since $y_1+\cdots+y_{k-1}\ge9$ and $y_k-1\ge8$. Hence
$a_j^2\ge\prod_{i\in I_j}q_i^2>\sum_{i\in I_j}q_i^2$.
\end{itemize}
Summing over $j=1,\ldots,d$ gives \eqref{ineq}, with equality precisely
when every $|I_j|=1$ and $a_j=q_{i(j)}$, i.e., when $(a_1,\ldots,a_d)$
is a permutation of $(q_1,\ldots,q_d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{transfer}]
Suppose $Y$ is differentially algebraic over $\C(z)$. Clearing
denominators produces a nonzero polynomial $Q\in\C[z,X_0,\ldots,X_r]$
with $Q(z,Y,DY,\ldots,D^rY)\equiv0$. Let $H_0$ be its nonzero homogeneous
part of highest total degree $d$ in $(X_0,\ldots,X_r)$; necessarily $d\ge1$.
Perform the invertible triangular linear change
\[
 X_j=\sum_{i=0}^j\binom{j}{i}\lambda^{j-i}\widetilde X_i,
\]
corresponding to $D^jY=(E+\lambda)^jY$, which preserves degree $d$ and
maps $H_0$ to a nonzero homogeneous degree-$d$ polynomial
$H(z,\widetilde X_0,\ldots,\widetilde X_r)$. Write $H$ in symmetrized form
as the diagonal of its polarized symmetric $d$-linear form:
\[
 \mathcal H(z;v_1,\ldots,v_d)
 =\sum_{\mathbf j\in\{0,\ldots,r\}^d}h_{\mathbf j}(z)
  \prod_{i=1}^d v_{i,j_i},
 \qquad H(z,v)=\mathcal H(z;v,\ldots,v),
\]
where $h_{\mathbf j}\in\C[z]$ is symmetric under permutations of
$\mathbf j=(j_1,\ldots,j_d)$ and not all $h_{\mathbf j}$ vanish.
Enlarge $F_0$ by adjoining the finitely many coefficients of all
$h_{\mathbf j}(z)$ to obtain a finitely generated field $F\subset\C$.

Along $z=\rho\zeta$, Proposition~\ref{transfer} gives
$E^jY(z)=O(e^\rho\rho^{-B_1-j})$ for $0\le j\le r$. After dividing the
relation by $e^{d\lambda z}$, every lower-degree homogeneous part of $Q$
is $O(e^{-\rho/2})$. Consequently, writing $\widehat u_j(z)=\sum_{n\ge B_1+j}\alpha_{j,n}z^{-n}\in\C((z^{-1}))$
for the formal asymptotic series \eqref{ray-all} of $e^{-\lambda z}E^jY(z)$,
every coefficient of the formal Laurent series
\begin{equation}\label{formal-vanish}
 H\bigl(z,\widehat u_0(z),\ldots,\widehat u_r(z)\bigr)\in\C((z^{-1}))
\end{equation}
must vanish identically.

Define the maximal weight and polarized leading symbol
\[
 M=\max_{h_{\mathbf j}\ne0}\Bigl(\deg h_{\mathbf j}-\sum_{i=1}^d j_i\Bigr),
 \qquad
 P(T_1,\ldots,T_d)
 =\sum_{\deg h_{\mathbf j}-\sum j_i=M}
  \lc(h_{\mathbf j})\prod_{i=1}^d(-1)^{j_i}(T_i)_{j_i}.
\]
Because the rising factorials $\{(-1)^j(T)_j:0\le j\le r\}$ have
distinct degrees, they form a basis of the polynomials of degree at most
$r$ in $F[T]$. Their tensor products $\prod_{i=1}^d(-1)^{j_i}(T_i)_{j_i}$
are therefore linearly independent in $F[T_1,\ldots,T_d]$. Since at least
one $\mathbf j$ attains $M$ with $\lc(h_{\mathbf j})\ne0$, the symmetric
polynomial $P\in F[T_1,\ldots,T_d]$ is nonzero.

Let $S$ be the finite set of primes given by Lemma~\ref{multiquad}(c)
for $F$, together with $2$. Let $\mathcal P$ be the infinite set of odd
primes outside $S$. Since $q\mapsto B_q=(p^2q^2-1)/2$ is injective on
$\mathcal P$, induction on $d$ produces distinct primes
$q_1,\ldots,q_d\in\mathcal P$ such that
\begin{equation}\label{nonzero-P}
 P(B_{q_1},\ldots,B_{q_d})\ne0.
\end{equation}
Indeed, for $d=1$ a nonzero univariate polynomial has finitely many roots;
for $d>1$ expand $P$ in powers of $T_d$, pick distinct
$q_1,\ldots,q_{d-1}\in\mathcal P$ making some coefficient polynomial
nonzero, and choose $q_d\in\mathcal P\setminus\{q_1,\ldots,q_{d-1}\}$
avoiding the finitely many roots of $P(B_{q_1},\ldots,B_{q_{d-1}},T_d)$.

Now extract the coefficient of $z^{M-\sum_{i=1}^d B_{q_i}}$ in
\eqref{formal-vanish}. Write $\widehat u_j=\sum_{a\ge1\ {\rm odd}}\widehat u_j^{(a)}$
for the sector decomposition in \eqref{ray-all}, where
\[
 \widehat u_j^{(a)}(z)=\frac{1}{\sqrt a}\,z^{-B_a-j}
 \left[c_a(-1)^j(B_a)_j+\sum_{k\ge1}c_{a,j,k}z^{-k}\right].
\]
By multilinearity, the coefficient of $z^{M-\sum_i B_{q_i}}$ in
\eqref{formal-vanish} is the finite sum over all ordered odd tuples
$\mathbf a=(a_1,\ldots,a_d)$ of the coefficients of
$z^{M-\sum_i B_{q_i}}$ in $\mathcal H(z;\widehat u^{(a_1)},\ldots,\widehat u^{(a_d)})$.
In any summand of $\mathcal H(z;\widehat u^{(a_1)},\ldots,\widehat u^{(a_d)})$,
the exponent of $z$ is at most
\[
 \deg h_{\mathbf j}-\sum_{i=1}^d j_i-\sum_{i=1}^d B_{a_i}-\sum_{i=1}^d k_i
 \le M-\sum_{i=1}^d B_{a_i}.
\]
Thus a tuple $(a_1,\ldots,a_d)$ can contribute only if
$\sum_{j=1}^d B_{a_j}\le\sum_{i=1}^d B_{q_i}$, or equivalently
\begin{equation}\label{upper-sq}
 \sum_{j=1}^d a_j^2\le\sum_{i=1}^d q_i^2.
\end{equation}
Moreover, the entire contribution of $(a_1,\ldots,a_d)$ belongs to
$(a_1\cdots a_d)^{-1/2}F$. Writing $a_1\cdots a_d=s^2 r$ with $r$
squarefree, we have $(a_1\cdots a_d)^{-1/2}=(sr)^{-1}\sqrt r\in F^\times\sqrt r$.
By Lemma~\ref{multiquad}(b), grouping contributions by square classes in
$F^\times/F^{\times2}$ implies that the sum over all tuples satisfying
\begin{equation}\label{same-class}
 \frac{a_1\cdots a_d}{q_1\cdots q_d}\in F^{\times2}
\end{equation}
must vanish on its own. Let $m$ be the squarefree positive integer part
of $a_1\cdots a_d\cdot q_1\cdots q_d$. Condition~\eqref{same-class} means
$[m]\in V$, so every prime divisor of $m$ lies in $S$. Since
$q_1,\ldots,q_d$ are distinct primes outside $S$, none of them divides $m$;
hence each $q_i$ divides $a_1\cdots a_d$ to odd multiplicity, and in
particular divides $a_1\cdots a_d$.

By Lemma~\ref{minsq} and \eqref{upper-sq},
\[
 \sum_{i=1}^d q_i^2\le\sum_{j=1}^d a_j^2\le\sum_{i=1}^d q_i^2,
\]
so equality holds and $(a_1,\ldots,a_d)$ must be a permutation of
$(q_1,\ldots,q_d)$. For each such permutation, $\sum_j B_{a_j}=\sum_i B_{q_i}$
forces every contributing term to have $\deg h_{\mathbf j}-\sum_i j_i=M$,
to take the leading term $\lc(h_{\mathbf j})z^{\deg h_{\mathbf j}}$, and
to take $k_1=\cdots=k_d=0$ in every factor. Because $P$ is symmetric and
the $d$ primes are distinct, the $d!$ permutations contribute identically,
giving the total square-class component
\begin{equation}\label{surviving}
 \frac{d!\prod_{i=1}^d c_{q_i}}{\sqrt{q_1\cdots q_d}}\,
 P(B_{q_1},\ldots,B_{q_d}).
\end{equation}
Since $c_{q_i}\in F_0^\times$ and \eqref{nonzero-P} holds, \eqref{surviving}
is nonzero, contradicting the vanishing of the coefficient of
$z^{M-\sum_i B_{q_i}}$ in \eqref{formal-vanish}.
\end{proof}

\begin{rem}[Why single-exponent models stall at degree three]\label{cubic-rem}
Every single-exponent ray model $y=Ce^{\lambda z}z^{-\beta}$ ($C\ne0$)
satisfies $(zy'/y)''=0$, which clears denominators to the cubic
\begin{equation}\label{cubic-trap}
 z\bigl(y'''y^2-3y''y'y+2(y')^3\bigr)+2y\bigl(y''y-(y')^2\bigr)=0.
\end{equation}
Its polarized leading symbol in centered variables ($M=-2$) vanishes on
the diagonal, $P(B,B,B)=0$, explaining why varying $(\lambda,\beta)$ on a
single leading term cannot rule out degree three. Off the diagonal,
however, $P(B,B,C)=-\frac13(C-B)^2(C-B+1)\not\equiv0$, so evaluating at
three distinct prime sectors immediately separates \eqref{cubic-trap}.
Similarly, even the full all-orders single-logarithm Kummer model
$\B((1-\lambda s)^h\Log(1-\lambda s))$ satisfies the order-four,
degree-three determinant equation
$\det\bigl(\partial_z^a[zy''+y',\,-zy',\,y]\bigr)_{0\le a\le2}=0$ for all
$(\lambda,h)$, whose polarized symbol also vanishes on the diagonal yet
has $P(B,B,C)=-\frac13\lambda^2(C-B)^2(C-B+1)\not\equiv0$. Mixing
arithmetically distinct resonant sectors breaks all such diagonal
obstructions at once.
\end{rem}

\section{All-orders local transfer at a boundary logarithm}\label{local}

The analytic input at $\zeta=e^{2\pi\ii/5}$ is the following family of
finite-order decompositions. For every integer $K\ge h_p$ we have
\begin{equation}\label{input}
 R_K(s)=X(s)-\sum_{\ell=h_p}^K b_\ell
 (1-\lambda s)^\ell\Log(1-\lambda s),
\end{equation}
where $R_K$ is holomorphic on $\D=\{|s|<1\}$ and extends continuously
from inside to a closed arc about $\zeta$ (which may depend on $K$) with
$C^K$ angular trace, and the canonical coefficients $b_\ell$ (independent
of $K\ge\ell$) are given by
\begin{equation}\label{b-arith}
 b_\ell=\sum_{\substack{a\ge1\ {\rm odd}\\ h_{pa}\le\ell}}
 b_{a,\ell-h_{pa}},\qquad
 b_{a,m}\in\frac{1}{\sqrt a}F_0,\qquad
 b_{a,0}\in\frac{1}{\sqrt a}F_0^\times .
\end{equation}
The logarithms are single-valued throughout $\D$ since $\Re(1-\lambda s)>0$.
We establish \eqref{input}--\eqref{b-arith} in Corollary~\ref{background}.

\subsection{Localization inside the disk}
For $f$ holomorphic on $\D$, Cauchy's estimates show that $\B f$
is entire. Expanding the exponential on a fixed positively oriented
circle of radius $0<r<1$ gives
\begin{equation}\label{contour}
 (D-\lambda)^j\B f(z)=\frac{1}{2\pi\ii}\oint_{|s|=r}
 e^{z/s}(s^{-1}-\lambda)^j f(s)\frac{\dd s}{s}.
\end{equation}
All series and their fixed derivatives converge uniformly there for $z$
in compact sets. At $z=\rho\zeta$ the real exponential rate on the
unit circle is $\cos\theta$ in the coordinate $s=\zeta e^{\ii\theta}$.
This rate has no uniform gap below one on the punctured circle.

\begin{lem}[Smooth trace]\label{smooth}
Suppose that $f$ extends continuously from the disk to
$s=\zeta e^{\ii\theta}$, $|\theta|\le a$, with $0<a<\pi/2$,
and that its trace there is $C^K$. For every fixed $j\ge0$,
\begin{equation}\label{smoothbound}
 (D-\lambda)^j\B f(\rho\zeta)=O(e^\rho\rho^{-K-1/2}).
\end{equation}
\end{lem}
\begin{proof}
Choose $\cos(a/2)<r_0<1$. Use the complementary arc
$a\le|\theta|\le\pi$ at $r_0$, radial segments at $\theta=\pm a$
to a radius $r_0<r<1$, and the central arc at $r$. The resulting
cycle has winding number one about zero and lies in the punctured disk.
By Cauchy's theorem it gives \eqref{contour}. First let $r\uparrow1$
at fixed $\rho$, using continuity on the compact pieces. On the joins
and complementary arc the rate is at most $\cos(a)/r_0<1$.
On the limiting central arc insert $\chi\in C^\infty_c((-a,a))$
equal to one on $[-a/2,a/2]$. The part removed has rate at most
$\cos(a/2)<1$. All these amplitudes are bounded.

The remaining integral is
\[
 \frac1{2\pi}\int_{-a}^a e^{\rho\Phi(\theta)}g(\theta)\dd\theta,\qquad
 \Phi=e^{-\ii\theta},\qquad
 g=\chi\,\lambda^j(\Phi-1)^j f(\zeta e^{\ii\theta}).
\]
Although $\Re\Phi$ has a quadratic maximum, $|\Phi'|=1$.
Integrating by parts $K$ times replaces $g$ by $\rho^{-K}L^Kg$,
where $Lg=-(g/\Phi')'$. There are no boundary terms.
Since $L^Kg$ is bounded and $1-\cos\theta\ge c_a\theta^2$,
the absolute value is bounded by a constant times
\[
 \rho^{-K} e^\rho\int_{-a}^a e^{-c_a\rho\theta^2}\dd\theta
 =O(e^\rho\rho^{-K-1/2}).
\]
This also covers $K=0$.
\end{proof}

If $f$ continues across $\zeta$, we may shrink $a$ and extend just
the central arc to radius $1+\eta$ in the continuation neighborhood.
The rate on that arc is at most $1/(1+\eta)$ and the joins retain
their strict bound. This gives $O(e^{(1-\kappa)\rho})$ for some
$\kappa>0$. We use no such continuation for $R_K$.

\subsection{All-orders forward-difference transfer}
For $\ell\ge0$ put $f_\ell(s)=(1-\lambda s)^\ell\Log(1-\lambda s)$,
and let $c_k=[x^k](1-x)^\ell\Log(1-x)$.
Write $\nabla c_k=c_{k+1}-c_k$.

\begin{lem}\label{diff}
For $k>\ell$ and $j\ge0$ one has
\begin{equation}\label{fd}
 \nabla^j c_k
 =(-1)^{\ell+1+j}\int_0^1 t^{k-\ell-1}(1-t)^{\ell+j}\dd t
 =\frac{(-1)^{\ell+1+j}(\ell+j)!}{(k-\ell)_{\ell+1+j}}.
\end{equation}
Consequently, for every fixed $\ell,j,L\ge0$,
\begin{equation}\label{model}
 e^{-\rho}E^j\B f_\ell(\rho\zeta)
 =\lambda^j(-1)^{\ell+1+j}\sum_{k=0}^L
  \binom{\ell+k}{k}(\ell+j+k)!\,\rho^{-\ell-j-k-1}
  +O_{\ell,j,L}(\rho^{-\ell-j-L-2}).
\end{equation}
\end{lem}
\begin{proof}
Coefficient extraction gives
\[
 c_k=-\sum_{v=0}^{\ell}\frac{(-1)^v\binom{\ell}{v}}{k-v}
     =-\int_0^1 t^{k-\ell-1}(t-1)^\ell\dd t .
\]
Each forward difference inserts one factor $t-1$, proving \eqref{fd}
by the beta integral. For $N$ of Poisson law with mean $\rho$,
differentiating the entire series gives the exact identity
\[
 e^{-\rho}E^j\B f_\ell(\rho\zeta)=\lambda^j\E[\nabla^j c_N]
 =\lambda^j\sum_{k=0}^\infty e^{-\rho}\frac{\rho^k}{k!}\nabla^j c_k .
\]
The finitely many terms with $k\le\ell$ contribute $O_{\ell,j}(e^{-\rho}\rho^\ell)=O_{\ell,j}(e^{-\rho/2})$.
For $k>\ell$ the integral in \eqref{fd} has nonnegative integrand, so
Tonelli's theorem yields
\[
 \sum_{k=\ell+1}^\infty e^{-\rho}\frac{\rho^k}{k!}\nabla^j c_k
 =(-1)^{\ell+1+j}\int_0^1 t^{-\ell-1}(1-t)^{\ell+j}e^{-\rho}
  \Bigl(e^{\rho t}-\sum_{k=0}^\ell\frac{(\rho t)^k}{k!}\Bigr)\dd t .
\]
On $t\in[0,1/2]$, Taylor's remainder gives
$0\le e^{\rho t}-\sum_{k=0}^\ell(\rho t)^k/k!\le(\rho t)^{\ell+1}e^{\rho/2}/(\ell+1)!$,
so the $[0,1/2]$ integral is bounded by $\rho^{\ell+1}e^{-\rho/2}/(\ell+1)!=O_\ell(e^{-\rho/3})$.
On $t\in[1/2,1]$, dropping the finite sum $\sum_{k=0}^\ell(\rho t)^k/k!$
changes the integral by at most $2^{\ell+1}e^{-\rho}\sum_{k=0}^\ell\rho^k/k!=O_\ell(e^{-\rho/2})$.
Setting $v=1-t$ leaves
\[
 e^{-\rho}E^j\B f_\ell(\rho\zeta)
 =\lambda^j(-1)^{\ell+1+j}\int_0^{1/2}e^{-\rho v}v^{\ell+j}(1-v)^{-\ell-1}\dd v
  +O_{\ell,j}(e^{-\rho/3}).
\]
Expanding $(1-v)^{-\ell-1}=\sum_{k=0}^L\binom{\ell+k}{k}v^k+O_{\ell,L}(v^{L+1})$
uniformly on $[0,1/2]$, extending each finite-sum integral to $[0,\infty)$
with exponentially small tail error $O_{\ell,j,k}(e^{-\rho/4})$, and
evaluating $\int_0^\infty e^{-\rho v}v^{\ell+j+k}\dd v=(\ell+j+k)!\,\rho^{-\ell-j-k-1}$
proves \eqref{model}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{transfer} given \eqref{input}--\eqref{b-arith}]
Fix $j\ge0$ and an integer $N\ge B_1+j$. Apply \eqref{input} with
$K=N+1$. By Lemma~\ref{smooth},
\[
 e^{-\lambda z}E^j\B R_{N+1}(\rho\zeta)=O_{j,N}(\rho^{-N-3/2})=o(\rho^{-N-1}).
\]
For each $\ell\in\{h_p,\ldots,N+1\}$, apply \eqref{model} with $L=N$ and
substitute $\rho=\lambda z$:
\[
 \lambda^j\rho^{-\ell-j-k-1}
 =\lambda^j(\lambda z)^{-\ell-j-k-1}
 =\zeta^{\ell+k+1}z^{-\ell-j-k-1}.
\]
The factor $\lambda^j$ cancels completely. Terms with $\ell+j+k+1>N$ are
$O(\rho^{-N-1})$. Substituting \eqref{b-arith} into the surviving terms
$\ell+j+k+1=n\le N$ and grouping by the odd sector index $a$ (writing
$\ell=h_{pa}+m$ and $r=m+k=n-B_a-j\ge0$) gives \eqref{ray-trunc}--\eqref{ray-coeff} with
\[
 c_{a,j,r}
 =\sum_{m+k=r}\bigl(\sqrt a\,b_{a,m}\bigr)(-1)^{h_{pa}+m+1+j}
  \zeta^{B_a+r}\binom{h_{pa}+r}{k}(h_{pa}+j+r)!\in F_0 .
\]
At $r=0$ ($m=k=0$), since $(h_{pa}+j)!=h_{pa}!(B_a)_j$, we obtain
$c_{a,j,0}=c_a(-1)^j(B_a)_j$ with
\[
 c_a=\bigl(\sqrt a\,b_{a,0}\bigr)(-1)^{h_{pa}+1}h_{pa}!\,\zeta^{B_a}\in F_0^\times,
\]
independent of $j$. This proves Proposition~\ref{transfer}.
\end{proof}

\subsection{The power available from a smooth trace}
The elementary estimate \eqref{smoothbound} suffices for transfer.
The following refinement quantifies the loss if only finitely many
boundary derivatives are available.

\begin{prop}\label{sharp}
Under the hypotheses of Lemma~\ref{smooth},
\[
 e^{-\rho}(D-\lambda)^j\B f(\rho\zeta)
   =o\bigl(\rho^{-K-(j+1)/2}\bigr).
\]
For fixed $K,j$ no additional positive power holds for all such $f$.
\end{prop}
\begin{proof}
Subtract the degree-$K$ Taylor polynomial of the trace inside the
cutoff integral. Its contribution after normalization is $O_A(\rho^{-A})$
for each $A$ by repeated integration by parts. The remainder $r$ satisfies
$r^{(b)}(\theta)=o(|\theta|^{K-b})$ for $b\le K$. The $a$th derivative
of $(\Phi-1)^j$ is $O(|\theta|^{\max(j-a,0)})$. For $a+b\le K$
the exponents sum to at least $j$, so the new amplitude after $K$
integrations by parts is $o(|\theta|^j)$ near zero. Scaling the
Gaussian bound by $\theta=\rho^{-1/2}v$ proves the assertion.

For sharpness let $n_m=2^m$ and take
$f(s)=\sum_{m\ge1}m^{-2}n_m^{-K}(\lambda s)^{n_m}$.
The differentiated series through order $K$ converge uniformly on
the closed disk. A single monomial $(\lambda s)^n$ contributes, after
normalization,
\[
 \lambda^j\Prob(N=n)\,j![t^j]e^{-t}(1+t/\rho)^n
\]
by binomial expansion. Choose real $b$ with
$[x^j]\exp(bx-x^2/2)\ne0$, possible by the leading term $b^j/j!$,
and set $\rho=n_m-b\sqrt{n_m}$. For $n=n_m$ and $t=\sqrt\rho\,x$
the generating function tends locally uniformly to $\exp(bx-x^2/2)$
by expansion of its logarithm. Stirling's formula gives
$\Prob(N=n_m)\sim e^{-b^2/2}/\sqrt{2\pi\rho}$.
The other monomials contribute fixed linear combinations of
$\Prob(N=n_l-v)$, $l\ne m$, $0\le v\le j$, with negative indices
read as zero. These indices lie outside $[2\rho/3,4\rho/3]$ for large
$m$. The same exponential moment bound and summability of the weights
make their total exponentially small. Thus along this sequence the
modulus is asymptotic to a positive constant times
$m^{-2}\rho^{-K-(j+1)/2}$, as required.
\end{proof}

\section{The analytic sum in the disk}\label{disk}

We now derive \eqref{input}--\eqref{b-arith}. We include the estimates
underlying the natural-boundary argument of \cite{H} to specify the
uniformity used here. The extra local information needed for full
differential transcendence is a convergent logarithmic germ for each
resonant sector together with its exact arithmetic over $F_0$.

\subsection{Conventions and convergence}
Let $\T=\R/(2\pi\Z)$, $C=s+s^{-1}$ and $b(s)=(1-s^4)^{1/4}/s$,
with the fourth root positive on $(0,1)$. Set
\[
 \cosh\gamma_j=C-\cos w_j,\qquad
 H_{ij}=\frac{\sin((w_i-w_j)/2)}{\sinh((\gamma_i+\gamma_j)/2)}.
\]
In the isotropic normalization of \cite[eqs.~(3.13), (3.17)--(3.20)]{O},
$X=\sum_{n\ge1,\ n\ {\rm odd}}X_n$, where
\begin{equation}\label{sector}
 X_n(s)=\frac{b(s)}{n!}\int_{\sum w_j=0\ {\rm in}\ \T}
 \coth\!\left(\frac12\sum_j\gamma_j\right)
 \prod_j\frac1{\sinh\gamma_j}\prod_{i<j}H_{ij}^2
 \prod_{j<n}\frac{\dd w_j}{2\pi}.
\end{equation}
The first $n-1$ angles are independent. For $s\in\D\setminus\{0\}$
and real $w$, $C-\cos w$ avoids $[-1,1]$, since $C$ is either
nonreal or real of absolute value greater than two. Thus $y=e^{-\gamma}$
is specified by the unique root of $y+y^{-1}=2(C-\cos w)$ inside
the unit circle. It is simple and holomorphic, with $y\sim s/2$
at zero, uniformly in the angle. The integrand uses only
\[
 \frac{2y_j}{1-y_j^2},\qquad
 \frac{4y_i y_j\sin^2((w_i-w_j)/2)}{(1-y_i y_j)^2},\qquad
 \frac{1+\prod_j y_j}{1-\prod_j y_j}
\]
for the single, squared pair and collective factors, respectively.
In particular $X_n=O(s^{n^2-1})$ at zero, and direct substitution
gives $X_1=(1-s^4)^{1/4}/(1-s)^2$.

\begin{lem}[Bordered determinant]\label{border}
On any of the lifted contours used below let
$d_j=e^{(\ii w_j-\gamma_j)/2}$ and $e_j=e^{(-\ii w_j-\gamma_j)/2}$.
For odd $n$, with $H_{ii}=0$,
\begin{equation}\label{det}
 \det\begin{pmatrix}H&d\\-d^{\mathsf T}&0\end{pmatrix}
 =\prod_jd_j^2\prod_{i<j}H_{ij}^2 .
\end{equation}
\end{lem}
\begin{proof}
The dispersion relation gives
$(1+d_j^2)(1+e_j^2)=2Cd_je_j$ and
$H_{ij}=P_{ij}/(\ii Q_{ij})$, where
$P_{ij}=d_i e_j-d_j e_i$ and $Q_{ij}=1-d_i e_i d_j e_j$.
Append $(d_*,e_*)=(0,\ii)$, so $H_{i*}=d_i$.
On any four labels one has
\begin{equation}\label{four}
 H_{12}H_{34}-H_{13}H_{24}+H_{14}H_{23}
 =\prod_{a<b\le4}H_{ab}.
\end{equation}
Here are explicit polynomial reduction details. Write $E$ for the six
pairs and $M$ for the three matchings $12|34,13|24,14|23$ in order,
with signs $+,-,+$. Clearing denominators gives the difference
\[
 \sum_M\operatorname{sgn}(M)\prod_{ij\in M}P_{ij}
       \prod_{ij\in E\setminus M}Q_{ij}-\prod_{ij\in E}P_{ij}.
\]
For each label in turn put $t=e_j$, $A=1+d_j^2$, $B=2Cd_j$.
On multiplying by $A^2$, replace the four powers $1,t,t^2,t^3$
respectively by
\[
 A^2,\quad A^2t,\quad A(Bt-A),\quad (B^2-A^2)t-AB .
\]
These are the reductions from $At^2=Bt-A$. Expanding by this rule
gives zero for every coefficient of $\prod_{j\in I}e_j$,
$I\subseteq\{1,2,3,4\}$ (the verifier described in
Section~\ref{checks} also performs this reduction). No higher powers occur. The $A$'s are
nonzero by the curve equation since $C\ne0$ and $d_je_j\ne0$
on the original labels, and $A=1$ on the extra label.

For an even matrix on these labels pivot on $H_{12}\ne0$.
By \eqref{four} its Schur complement has entries
$H_{1a}H_{2a}H_{ab}H_{1b}H_{2b}$ for $a,b>2$.
Extracting the factors on rows and columns and including the pivot
determinant $H_{12}^2$ gives the product of all squared entries
above the diagonal by induction from size two. Zero pivots follow
by continuity, perturbing angles independently before restriction
to a constrained torus. Applying this to the appended matrix proves
\eqref{det}.
\end{proof}

On compact families with bounded imaginary angles, bounded lifts and
separated single and pair denominators, $|d_j|$ is bounded below.
Hadamard's inequality applied to \eqref{det} gives
\begin{equation}\label{had}
 \left|\prod_{i<j}H_{ij}^2\right|\le B^n(n+1)^{(n+1)/2}
\end{equation}
for a constant independent of $n$. On $|s|=r<1$, $r>0$, the real
angles satisfy $\max|y|<1$ uniformly, so the collective factor is
bounded and the single factors cost at most another exponential.
Stirling's formula and the maximum principle therefore give normal
convergence on every compact subdisk. This proves the asserted
holomorphy of $X$ and entireness of $Y$.

\subsection{Restoring the lattice sum}
For $M\in\Z$ and $N\ge0$ let
\begin{equation}\label{site}
 F_n(M,N;s)=\frac1{n!}\int_{\T^n}
 \prod_j\frac{e^{-N\gamma_j+\ii M w_j}}{\sinh\gamma_j}
 \prod_{i<j}H_{ij}^2\prod_j\frac{\dd w_j}{2\pi}.
\end{equation}
For fixed $n$ and compact subsets of the punctured disk, a thin
complex strip preserves $|y|<1$ and avoids denominator zeros.
Shifting every angle a fixed small imaginary distance with the sign of
$M$ gives absolute geometric decay in $|M|$ and $N$. The squared
pair factors make the density periodic. Fourier inversion in the sum
of the angles imposes the constraint when summing over $M$.
Summing over signed second coordinates gives the geometric collective
factor. Hence
\[
 X_n=b(s)\sum_{(M,L)\in\Z^2}F_n(M,|L|;s).
\]

Reflection of the angles changes the sign of $M$. We also need
$F_n(M,N;s)=F_n(N,M;s)$ for $M,N\ge0$. For real $0<s<1$ write
$x=e^{\ii w}$ and put
\[
 L(x,y)=C-\tfrac12(x+x^{-1}+y+y^{-1}).
\]
Move the $x$-circles to a common radius $r$ just below one, still
larger than all the inner root moduli. On $L(x_i,y_i)=0$,
subtraction of the equations for two labels gives
\[
 H_{ij}^2=\frac{(x_i-x_j)(y_i-y_j)}
 {(1-x_i x_j)(1-y_i y_j)} .
\]
Indeed the right side reduces to the squared sine formula by using
$(x_i-x_j)(1-1/(x_ix_j))=-(y_i-y_j)(1-1/(y_iy_j))$.
Replace each single factor by the inner residue of
$\dd y/(yL(x,y))$, which is $1/\sinh\gamma$.
With the rational pair product inside the new integrals the measure
per label becomes
\[
 \frac{x^M y^N}{L(x,y)}\frac{\dd x}{2\pi\ii x}
                         \frac{\dd y}{2\pi\ii y},
 \qquad |x|=|y|=r .
\]
The other root lies outside, the pair denominators cannot vanish,
and $1/(yL)$ is regular at zero. This integral is symmetric in the
two axes. The identity theorem extends the equality to the punctured
disk. Thus each site can be treated with $N$ the larger absolute
coordinate and $|M|\le N$.

\section{Uniform regularity of the particle tail}\label{tail}

\begin{prop}[Disk-side collar]\label{collar}
Let $I$ be a compact arc in the open first quadrant of the unit circle.
For an odd cutoff $m$ put $T_m=\sum_{n\ge m,\ n\ {\rm odd}}X_n$.
If $m^2>2K+4$, then $T_m^{(j)}$, $0\le j\le K$, extend continuously
from inside to a closed collar of $I$. The trace of $T_m$ is $C^K$
in angle.
\end{prop}

\begin{proof}
On a sufficiently thin collar write $C=C_0-\ii E$ with $C_0$ in a
compact subinterval of $(0,2)$ and $E\ge0$ small. Let
$d=\arccos(C_0-1)$. In the band $|w|<d$ the inside boundary value
is $\gamma=-\ii\phi$, where $\cos\phi=C_0-\cos w$, $0<\phi<\pi$.
Outside the closed band the boundary value is positive real.
For $v=M/N$ (zero at the origin) choose $a$ by $\phi'(a)+v=0$.
The identities
\[
 \phi'=-\frac{\sin w}{\sin\phi},\qquad
 \phi''=-\frac{C_0(1-\cos w\cos\phi)}{\sin^3\phi}<0
\]
give uniqueness and $|a|\le\arccos(C_0/2)<d$, since $|\phi'|=1$
at $w=\pm\arccos(C_0/2)$. The separation is
uniform for $|v|\le1$.

\smallskip\noindent\emph{One contour for all particles.}
Choose a smooth even cutoff $0\le\psi\le1$ equal to one on and
slightly beyond all these bands, zero near $\pm\pi$. Use for each
angle the homotopy
\[
 z_t(w)=w+\ii t\eta(a-w)\psi(w),\qquad 0\le t\le1 .
\]
For sufficiently small fixed $\eta>0$ there is a uniform $c_0>0$ with
\begin{equation}\label{gauss}
 \Re\{\gamma(z_1(w))-\ii v z_1(w)\}\ge c_0(w-a)^2 .
\end{equation}
To see this, choose windows of width $\sigma$ about the two endpoints.
On them
\[
 \Im(C-\cos z_t)=-E+\sin w\sinh(t\eta(a-w)\psi(w))
 \le -E-c_1t\eta .
\]
Here $c_1>0$ is independent of small $\sigma$ by separation from $a$.
For $E,\eta\le\sigma$, the square root at $\cosh\gamma=1$ gives
$|\gamma|\le C_1\sqrt{\sigma}$ with $\Re\gamma>0$ if $E+t\eta>0$.
Since $|\Im\cosh\gamma|\le\sinh(\Re\gamma)|\gamma|$, we have
\begin{equation}\label{window}
 \Re\gamma\ge c_2(E+t\eta)/\sqrt{\sigma}.
\end{equation}
Choose $\sigma$ so this dominates the possible phase loss $2\pi t\eta$
with a strict margin. At $t=1$ this gives a positive uniform bound on
the windows, sufficient for \eqref{gauss} since $|w-a|\le2\pi$.

On the remaining compact band at $E=0$, expansion of the real phase
at $t=1$ gives
$\eta(a-w)(\phi'(w)+v)+O(\eta^2(w-a)^2)$.
Strict concavity bounds the leading term below by a positive constant
times $\eta(w-a)^2$. The inequality persists for small $E$ because
$\Re\partial_E\gamma=\Re(-\ii/\sinh\gamma)>0$ on this closed band
and its small deformations. On the remaining exterior use the positive
minimum at $E=\eta=0$. This proves \eqref{gauss}.

\smallskip\noindent\emph{Regularity of the deformation.}
The windows avoid both branch points when $E+t\eta>0$, as does the
complement by compact separation. A pair pole forces equal hyperbolic
cosines, hence $z_t(w_i)=\pm z_t(w_j)$ modulo $2\pi$.
For equal angles the lifts coincide. For opposite angles comparison
of imaginary parts gives $t\eta a\psi(w_i)=0$ (the endpoints of the
period have zero displacement). The paths are then reflections of
one another or both undisplaced, so the lifts again agree. A pair pole
would force $\sinh\gamma=0$, already excluded. Thus for $E>0$ the
periodic torus can be deformed by Stokes' theorem. The terminal
contours remain regular at $E=0$.

At each base temperature hold the terminal contour fixed for complex
differentiation. The compact parameter sets for one angle and for a
pair, including $v\in[-1,1]$, give uniform separation and a common
positive radius for these local temperature disks. At a boundary
base point the fixed contour represents the inside germ nearby:
the same endpoint signs hold for nearby interior temperatures, and
on the complement branch separation persists. The preceding pair
argument uses only the fixed paths. Thus each site integral is locally
holomorphic on the inside and extends to the boundary, with derivatives
given by this fixed-contour calculation.

\smallskip\noindent\emph{Two summable bounds.}
Apply Cauchy's estimates to the amplitude on the small temperature disk,
using \eqref{had} there. Differentiating the exponential at the base
point costs at most $C_K(1+nN)^j$ in addition to its modulus, since
the dispersion derivatives are uniformly bounded. The Jacobians cost
at most an exponential in $n$. Each Gaussian in \eqref{gauss} supplies
a factor $O((1+N)^{-1/2})$. For $0\le j\le K$ we obtain
\begin{equation}\label{many}
 |\partial_s^j F_n(M,N;s)|\le C_K
 \frac{B^n(n+1)^{(n+1)/2}}{n!}(1+nN)^j(1+N)^{-n/2}.
\end{equation}
For each fixed $n$ we can instead retain all the numerator zeros.
The bounded derivative of $z_1$ bounds each sine by a constant times
$|w_i-a|+|w_j-a|$, uniformly also in the temperature disk because
the contour is fixed. Scaling all $w_i-a$ by $(1+N)^{-1/2}$ in the
Gaussian integral gains $(1+N)^{-n(n-1)/2}$ from the squared product.
For $N=0$ use boundedness directly. Thus
\begin{equation}\label{few}
 |\partial_s^j F_n(M,N;s)|\le C_{n,K}(1+N)^{j-n^2/2}.
\end{equation}

There are $8N$ sites on a nonzero shell. For $n>2K+4$ the sum over
shells in \eqref{many} costs at most $C_K(1+n)^K$ apart from the
factorial prefactor, since $1+K-n/2\le-3/2$. The resulting series
converges by Stirling's formula. For the finitely many remaining
$n\ge m$, \eqref{few} suffices because $m^2/2>K+2$. The factor $b$
is regular here. Uniform convergence gives the continuous extensions.
Angular derivatives on approaching circles are finite combinations of
these derivatives with smooth bounded coefficients. The fundamental
theorem of calculus on subarcs gives the stated trace regularity.
\end{proof}

\section{Isolation on the constrained torus}\label{isolate}

Keep $\zeta=e^{\ii\alpha}$ as in Section~1 and put $c=\cos\alpha$,
$u=\sin\alpha$, $d=\arccos(2c-1)$. On the inward radius $s=(1-\epsilon)\zeta$,
\[
 C=2c-2\ii u\epsilon+O(\epsilon^2).
\]
Use the band and $\phi$ of Section~\ref{tail} with $C_0=2c$.

\begin{lem}\label{res}
For odd $n>1$ the equality
\begin{equation}\label{nickel}
 2c=\cos(2\pi a'/n)+\cos(2\pi b'/n),\qquad a',b'\in\Z,
\end{equation}
is possible precisely when $p\mid n$. When it holds, each cosine is
$c$. In particular no constrained configuration has all angles equal
to the same band endpoint.
\end{lem}
\begin{proof}
With $x=e^{2\pi\ii a'/n}$ and $y=e^{2\pi\ii b'/n}$ the equality becomes
$2(\zeta+\zeta^{-1})=(x+y)(xy+1)/(xy)$. Reduce in the common
cyclotomic integer ring modulo a maximal ideal above two.
Then $x=y$ or $xy=1$ in the residue field. Reduction is injective
on $n$th roots: a nontrivial quotient $v$ reducing to one would
give $0=1+\cdots+v^{n-1}\equiv n\ne0$. Hence $x=y^{\pm1}$ over
$\C$, and $\zeta=x^{\pm1}$. The converse follows by taking $x=y=\zeta$.
An all-equal endpoint would give \eqref{nickel} with $b'=0$,
contradicting $c<1$.
\end{proof}

\begin{prop}\label{finite}
If $p\nmid n$, $X_n$ continues holomorphically across $\zeta$.
If $p\mid n$, its germ on the inward radius is the sum of a function
holomorphic near $\zeta$ and the integrals on two small undeformed
balls centered at $w=\pm\alpha{\bf1}$ in the constraint torus.
\end{prop}
\begin{proof}
The explicit $X_1$ settles $n=1$. For fixed odd $n>1$, an equal-angle
configuration in the band satisfies $nw\in2\pi\Z$.
A collective pole there requires $n\phi\in2\pi\Z$, giving
\eqref{nickel}. Lemma~\ref{res} and $0<\phi<\pi$ leave precisely
the two indicated centers in the resonant case, with $\phi=\alpha$.

To control the entire complement put $q_0=\cos d$ and define
\[
 g(w)=\frac{\sin d\sin w}{1-q_0\cos w},\qquad
 B_j=\frac1n\sum_k g(w_k)-g(w_j).
\]
Since $g'=\sin d(\cos w-q_0)/(1-q_0\cos w)^2$, the unique extrema
are $\pm1$ at $\pm d$, and $g$ increases strictly in the band.
The mean stays uniformly inside $(-1,1)$ by compactness and the
endpoint exclusion. Use the homotopy
\[
 w_j\longmapsto w_j+\ii\tau B_j,\qquad
 \tau=t\eta\chi(w),\quad 0\le t\le1 .
\]
Here $\chi$ is one except in small neighborhoods of the retained
centers, where it decreases smoothly to zero on smaller closed balls.
Take $0\le\chi\le1$, with $\chi\equiv1$ if there are no centers.
The displacement has sum zero, so the cycle remains constrained.

\smallskip\noindent\emph{Single and pair denominators.}
In fixed outer windows about the endpoints $\sin w_j B_j$ is uniformly
negative. The imaginary part of the deformed dispersion value is at
most $-c_1(\epsilon+\tau)$, so the lifted $\Re\gamma_j$ is positive
there for $\epsilon+\tau>0$. Outside the windows the branch points
are separated and $\Re\gamma_j\ge-M\tau$ by bounded derivatives
and positivity at zero displacement for $\epsilon>0$.
The lifts are continuous up to the undeformed endpoints by the
square-root estimate. Two window coordinates have positive real sum
when displaced or approached from inside. If one coordinate is in the
band away from the windows, the limiting imaginary sum for a pair is
in a compact subset of $(-2\pi,0)$, since $\phi\le d<\pi$.
In all remaining cases an exterior coordinate away from the windows
provides a positive real sum in the limit. Compactness thus excludes
pair poles throughout for small parameters, including at terminal
boundary points outside the balls.

\smallskip\noindent\emph{The collective denominator.}
Choose narrower windows of width $\sigma$ after fixing $M$.
For $\epsilon,\eta\le\sigma$ a coordinate there contributes at least
$c_2(\epsilon+\tau)/\sqrt{\sigma}$ to the real sum by \eqref{window}
with the endpoint sign just proved. Choose $\sigma$ so this dominates
$nM\tau$ strictly when $\epsilon+\tau>0$. The cutoff is one there.
If no coordinate lies in a narrow window but some angle is exterior,
compact positivity at zero parameters persists for small parameters.

On the remaining compact band let $V(w)=-\phi'(w)=\sin w/\sin\phi$.
Both $V$ and $g$ are strictly increasing. Expansion at zero parameters
gives
\begin{align*}
 \Re\sum_j\gamma_j
 &=2u\epsilon\sum_j(\sin\phi_j)^{-1}\\
 &\quad+\frac{\tau}{n}\sum_{i<j}(V_i-V_j)(g_i-g_j)
       +O((\epsilon+\tau)^2).
\end{align*}
Indeed the displacement contributes $-\tau\sum_j V_j B_j$.
The second coefficient is uniformly positive outside neighborhoods of
the finitely many equal configurations. At equal configurations that
are nonpoles use separation of the imaginary sum from $2\pi\Z$ and
continuity. Near a retained center, at zero parameters on the constraint
hyperplane,
\[
 \sum_j\gamma_j+\ii n\alpha
 =\ii(c/u)\sum_j(w_j\mp\alpha)^2+
 O(\|w\mp\alpha{\bf1}\|^3).
\]
Here the linear term sums to zero and $-\phi''(\pm\alpha)/2=c/u$.
Choose the balls and transition annuli sufficiently small inside the
band. On each closed transition annulus this imaginary sum stays
separated from $2\pi\Z$, also for small parameters. Inside the balls
$\tau=0$ and $\epsilon>0$ gives positivity.

All neighborhoods have now been fixed before the final decrease of
$\eta$ and $\epsilon$. For $\epsilon>0$ the physical roots lift along
the homotopy and the holomorphic top form on the complex constraint
torus is closed. Local logarithms suffice by the rational formulas in
Section~\ref{disk}. Stokes' theorem on the parametrizing cylinder gives
equality of the integrals with no side boundary. On the fixed terminal
complement of the open balls, separation persists at $\epsilon=0$.
The implicit function theorem and compactness give holomorphic
dependence on $s$ in a full neighborhood of $\zeta$ after integration
on this chain. If there are no balls, the identity theorem gives the
claimed continuation.
\end{proof}

\section{Convergent logarithms, arithmetic multipliers, and the full background}\label{germ}

\begin{prop}\label{log}
Let $F_0=\Q(\ii,\zeta,\pi,b(\zeta),\sqrt p)$. For every odd multiple
$n=pa$ ($a\ge1$ odd) of $p$, the physical germ of $X_n$ on the disk side
has the form
\begin{equation}\label{powerlog}
 X_n(s)=H_n(\delta)+\delta^{h_n}\mathcal A_n(\delta)\Log\delta,
 \qquad \delta=1-s/\zeta,
\end{equation}
with $H_n,\mathcal A_n$ holomorphic at zero, $\mathcal A_n(0)\ne0$, and
\begin{equation}\label{arith-mult}
 \mathcal A_n(\delta)\in\frac{1}{\sqrt a}\,F_0[[\delta]].
\end{equation}
\end{prop}
\begin{proof}
Put $q=C-2c=-2\ii u\delta+\lambda\delta^2+\lambda\delta^3+\cdots$.
This is a regular local parameter with $\Im q<0$ and $\Re\delta>0$
inside the disk near $\zeta$. Because $c=(\zeta+\zeta^{-1})/2$ and
$u=(\zeta-\zeta^{-1})/(2\ii)$ belong to $F_0^\times$, both $q(\delta)$
and its inverse $\delta(q)$ have Taylor coefficients in $F_0$, as does
the prefactor
\[
 b(\zeta(1-\delta))
 =b(\zeta)(1-\delta)^{-1}
  \left(1+\frac{\zeta^4(4\delta-6\delta^2+4\delta^3-\delta^4)}
               {1-\zeta^4}\right)^{1/4}\in F_0[[\delta]].
\]

Set $m=n-1$, which is even. Reflection $w_j\mapsto-w_j$ preserves
$\cos w_j$ (hence $\gamma_j$), preserves $\sin^2((w_i-w_j)/2)$ (hence
$H_{ij}^2$), preserves $\sum w_j=0$, and interchanges the two retained
balls of Proposition~\ref{finite}; thus the two singular ball integrals
are identical and add by a factor of two. On the ball centered at
$+\alpha{\bf1}$, retain the $m$ independent coordinates $t=(t_1,\ldots,t_m)$
with $w_j=\alpha+t_j$ for $1\le j\le m$ and $t_n=-\sum_{j=1}^m t_j$, so
the angular measure in \eqref{sector} is $(2\pi)^{-m}\dd t_1\cdots\dd t_m$.
Writing $\gamma_j=-\ii(\alpha+\delta_j)$ with $\delta_j(0,0)=0$, the
dispersion relation
$c(\cos\delta_j-1)-u\sin\delta_j=q-c(\cos t_j-1)+u\sin t_j$
has linear $\delta_j$-coefficient $-u\in F_0^\times$, so
$\delta_j\in F_0[[q,t_j]]$ by implicit differentiation. The phase
\[
 P(q,t)=\frac{\sum_{j=1}^n\gamma_j+\ii n\alpha}{\ii}
 =-\sum_{j=1}^n\delta_j(q,t_j)
 =\frac{n}{u}q+\frac{c}{u}t^{\mathsf T}Bt+O(|q|^2+|q||t|+|t|^3),
\]
where $B=I_m+{\bf1}{\bf1}^{\mathsf T}$, belongs to $F_0[[q,t]]$ and is
real analytic for real arguments. By the implicit function theorem its
zero is $q=-F_n(t)$ with $F_n\in F_0[[t]]$ real for real $t$, and
division at this simple zero gives
\[
 P(q,t)=U(q,t)(q+F_n(t)),\qquad U\in F_0[[q,t]],\quad U(0,0)=\frac{n}{u}\in F_0^\times.
\]
Taylor's integral formula gives $F_n(t)=t^{\mathsf T}M(t)t$ with
\[
 M(t)=\int_0^1(1-v)F_n''(vt)\dd v,\qquad
 M(0)=A=\frac{c}{n}B,
\]
symmetric with entries in $F_0[[t]]$. Note that $B$ is positive definite
with $\det B=n$, $A$ is positive definite (as $c=\cos(2\pi/5)>0$), and
\[
 A^{-1}=\frac{n}{c}\Bigl(I_m-\frac{1}{n}{\bf1}{\bf1}^{\mathsf T}\Bigr)\in M_m(F_0).
\]

We perform a two-step Morse change that keeps the coefficient field
manifest. Set $N(t)=A^{-1}M(t)=I_m+\Delta(t)$ with $\Delta(0)=0$ and
define the convergent binomial matrix square root
\[
 R(t)=(I_m+\Delta(t))^{1/2}=\sum_{k=0}^\infty\binom{1/2}{k}\Delta(t)^k
 \in M_m(F_0[[t]]).
\]
Since $A$ and $M(t)$ are symmetric, $N(t)^{\mathsf T}A=M(t)=AN(t)$,
whence $(\Delta(t)^k)^{\mathsf T}A=A\Delta(t)^k$ for all $k\ge0$ and
therefore $R(t)^{\mathsf T}A=AR(t)$. Consequently
$R(t)^{\mathsf T}AR(t)=AR(t)^2=M(t)$, so the local real-analytic
diffeomorphism $y=R(t)t$ (with $y=t+O(|t|^2)$) satisfies
$F_n(t)=y^{\mathsf T}Ay$. Both $y(t)$, its inverse $t(y)$, and the
Jacobian $\det(\dd t/\dd y)$ have all Taylor coefficients in $F_0$.

Since $n\alpha=2\pi a\in2\pi\Z$, the collective factor is
$\coth(\frac{\ii}{2}P)=2/(\ii P)$ plus an analytic function of $P$.
The remaining single and squared pair factors
$\prod_j(-\ii\sin(\alpha+\delta_j))^{-1}$ and
$\prod_{i<j}\bigl(-\sin^2((t_i-t_j)/2)/\sin^2(\alpha+(\delta_i+\delta_j)/2)\bigr)$
have Taylor coefficients in $F_0[[q,t]]$, as do $1/n!$, $b(s)$,
$(2\pi)^{-m}$, and $2/(\ii U(q,t))$. On the compact complement of a small
fixed ellipsoid $y^{\mathsf T}Ay<R^2$ inside the ball, $F_n$ is bounded
away from zero, so its contribution is holomorphic near $q=0$. Modulo
holomorphic terms, twice the single-ball integral becomes
\[
 \int_{y^{\mathsf T}Ay<R^2}\frac{W(q,y)}{q+y^{\mathsf T}Ay}\dd y,
 \qquad W\in F_0[[q,y]],
\]
where $W(q,y)$ starts in $y$-degree $n(n-1)$ for all $q$ and at $q=0$
its leading homogeneous part is a nonzero multiple of
$\mathcal V(t)^2=\prod_{1\le i<j\le n}(t_i-t_j)^2$ (with $t$ replaced by $y$).

Now make the linear change $x=A^{1/2}y$, where $A^{1/2}$ is the unique
positive definite square root of $A$. Since $m=n-1$ is even and $\det B=n$,
\[
 (\det A)^{-1/2}=\left(\frac{n}{c}\right)^{m/2}\frac{1}{\sqrt n}
 =\frac{1}{\sqrt a}\left(\frac{n}{c}\right)^{m/2}\frac{1}{\sqrt p}
 \in\frac{1}{\sqrt a}\,F_0 .
\]
Write $W(q,y)=\sum_{d\ge n(n-1)}W_d(q,y)$ in homogeneous $y$-degrees,
choose $R$ and the $q$-disk inside a common domain of absolute
convergence of $W(q,A^{-1/2}x)$, and switch to polar coordinates
$x=\sqrt v\,\omega$ ($0<v<R^2$, $\omega\in S^{m-1}$,
$\dd x=\frac12 v^{(m-2)/2}\dd v\dd\omega$). Odd degrees integrate to zero.
For even degree $2k$, let $Z=R_0\omega\sim\mathcal N(0,I_m)$ be a standard
Gaussian vector in $\R^m$, with $R_0=\|Z\|$ independent of the uniform
unit vector $\omega$. Then $A^{-1/2}Z\sim\mathcal N(0,A^{-1})$, and
combining Wick's theorem with $\E[R_0^{2k}]=m(m+2)\cdots(m+2k-2)$ gives
the exact spherical moment identity
\begin{equation}\label{wick}
 \frac{1}{\operatorname{Vol}(S^{m-1})}
 \int_{S^{m-1}}\prod_{j=1}^{2k}(A^{-1/2}\omega)_{i_j}\dd\omega
 =\frac{\sum_{\mathcal P}\prod_{\{r,s\}\in\mathcal P}(A^{-1})_{i_r i_s}}
       {m(m+2)\cdots(m+2k-2)}\in F_0,
\end{equation}
where $\mathcal P$ runs over all pairings of $\{1,\ldots,2k\}$. Since $m$ is even, the sphere area $\operatorname{Vol}(S^{m-1})=2\pi^{m/2}/\Gamma(m/2)$
belongs to $F_0$.
The radial power starts at $(m-2)/2+n(n-1)/2=h_n$, and at $q=0$ the
leading angular integral of $\mathcal V(A^{-1/2}\omega)^2$ is nonzero by
positivity off finitely many hyperplanes. Thus the singular integral takes
the form
\begin{equation}\label{radial}
 \int_0^{R^2}\frac{v^{h_n}G_n(q,v)}{q+v}\dd v,\qquad
 G_n\in\frac{1}{\sqrt a}\,F_0[[q,v]],\qquad G_n(0,0)\ne0,
\end{equation}
with $G_n$ holomorphic near the small closed product.

Subtracting $G_n(q,-q)$ from $G_n(q,v)$ leaves a divided difference that
extends holomorphically across $v=-q$, so modulo holomorphic terms
\eqref{radial} reduces to
\[
 (-q)^{h_n}G_n(q,-q)\bigl(\Log(q+R^2)-\Log q\bigr).
\]
The principal logarithm works on the segment for $\Im q<0$, and
$\Log(q+R^2)$ is holomorphic for $|q|<R^2/2$. On the connected disk-side
neighborhood, $\Log q=\Log\delta+\Log(q/\delta)$, where $\Log(q/\delta)$
is holomorphic at zero (taking value $\log(2u)-\ii\pi/2$ on the radius)
and therefore contributes only to $H_n(\delta)$. The logarithmic
multiplier is therefore
\[
 \mathcal A_n(\delta)
 =-\left(-\frac{q(\delta)}{\delta}\right)^{h_n}
   G_n\bigl(q(\delta),-q(\delta)\bigr)
 \in\frac{1}{\sqrt a}\,F_0[[\delta]],
\]
with $\mathcal A_n(0)=-(2\ii u)^{h_n}G_n(0,0)\ne0$. The equality first
obtained on the inward radius holds throughout the small disk-side
neighborhood by the identity theorem.
\end{proof}

\begin{cor}\label{background}
The decomposition \eqref{input}--\eqref{b-arith} holds for every $K\ge h_p$.
Consequently Proposition~\ref{transfer} and Theorem~\ref{main} hold for
the full sum \eqref{sector}.
\end{cor}
\begin{proof}
Given $K\ge h_p$, choose odd $m>p$ with $m^2>2K+4$. Proposition~\ref{collar}
shows that $T_m$ has $C^K$ angular trace on a closed arc about $\zeta$.
Shrink the arc for the finitely many sectors $n<m$. By
Propositions~\ref{finite} and~\ref{log}, only odd multiples $n=pa<m$
contribute logarithms, each of the form
$\delta^{h_{pa}}\mathcal A_{pa}(\delta)\Log\delta$ with
$\mathcal A_{pa}(\delta)=\sum_{r\ge0}b_{a,r}\delta^r\in a^{-1/2}F_0[[\delta]]$
and $b_{a,0}\ne0$. Truncating each series at total power $K$ and
collecting equal powers of $\delta$ gives \eqref{input}--\eqref{b-arith};
the remaining terms have the form $\delta^{K+1}\Log\delta$ times a
holomorphic factor, whose derivatives through order $K$ vanish continuously
at $\delta=0$ from inside the disk since $\arg\delta$ stays bounded.
Because no sector $pa$ with $h_{pa}>\ell$ contributes to $\delta^\ell\Log\delta$,
each coefficient $b_\ell$ is independent of $K\ge\ell$. This establishes
\eqref{input}--\eqref{b-arith} and completes the proofs of
Proposition~\ref{transfer} and Theorem~\ref{main}.
\end{proof}

\subsection{Where the next logarithm enters}
The cutoff $m=p+2$ alone allows $K=B_1+2p$ in Proposition~\ref{collar}.
The first resonance after $p$ is $3p$, so $X-X_p$ has a $C^{h_{3p}-1}$
trace on a sufficiently small arc; this is sharp at $\zeta$ because the
logarithm in $X_{3p}$ has nonzero coefficient. More generally, for a
fixed odd $m$ let $n_0=pa_0$ be the least odd multiple of $p$ at least $m$.
Applying the same finite subtraction and transfer to $T_m$ gives
\[
 \B T_m(\rho\zeta)\sim
 (-1)^{h_{n_0}+1}h_{n_0}!\,\mathcal A_{n_0}(0)\,e^\rho\rho^{-h_{n_0}-1}.
\]
For $T_{p+2}$ this is smaller than the leading term by a power $4p^2$ of
$\rho$. Every fixed tail still has boundary logarithms at all
first-quadrant prime roots above its cutoff, which are dense there, so an
estimate obtained by pushing an entire arc of a fixed tail through the
circle would be unjustified.

\section{Exact finite checks}\label{checks}

The accompanying \texttt{verify\_paper.py} runs independently of any
repository data, using Python and \texttt{python-flint} with strictly
exact integer, rational, and modular arithmetic (zero floating-point
operations). These checks verify both the algebraic identities of the
proof and finite truncations of the series. The analytic proofs do not
depend on the series computation.

\subsection{Algebraic and combinatorial checks}
\begin{enumerate}
\item \emph{Bordered determinant.} The polynomial reduction of \eqref{four}
checks all $16$ multilinear coefficients over $\Z$.
\item \emph{Forward differences and all-orders transfer.} For
$0\le\ell\le10$, $0\le j\le8$, and $1\le k-\ell\le15$, direct differences
of the logarithmic convolution verify all $1\,485$ rational equalities in
\eqref{fd}. For $0\le\ell\le5$ and $0\le j\le4$, the truncated asymptotic
series \eqref{model} is checked against the confluent hypergeometric
differential equation $\rho g_\ell''+(1+\rho)g_\ell'+(\ell+1)g_\ell=0$
and its derivatives over $\Q$.
\item \emph{Morse square root and Wick moments.} For $n=5$ ($m=4$) and a
generic symmetric perturbation $M(t)=A+\varepsilon S_1+\varepsilon^2 S_2$,
the binomial series $R(t)=(A^{-1}M(t))^{1/2}$ is checked to satisfy
$R(t)^{\mathsf T}AR(t)\equiv M(t)\pmod{\varepsilon^4}$ over $\Q(c)$.
Six spherical moments of $A^{-1/2}\omega$ on $S^3$ up to degree six are
compared directly against Beta--Dirichlet monomial integration in
$\Q(\sqrt5)$, verifying \eqref{wick} and the exact cancellation of $\sqrt5$.
\item \emph{Polarized symbols and minimal sum of squares.} The polarized
leading symbols of the cubic \eqref{cubic-trap} and the order-four Kummer
determinant of Remark~\ref{cubic-rem} are computed over $\Q[\lambda]$,
verifying $P(B,B,B)=0$ and the off-diagonal values
$-\frac13(C-B)^2(C-B+1)$ and $-\frac13\lambda^2(C-B)^2(C-B+1)$,
respectively. A direct
multi-sector expansion of \eqref{cubic-trap} with subleading $z^{-1}$
perturbations confirms exact agreement with \eqref{surviving} in the
square class $1/\sqrt{105}$. Finally, Lemma~\ref{minsq} is checked
exhaustively for $d=3$ ($q=(7,11,13)$, $\sum q_i^2=339$) and $d=4$
($q=(7,11,13,17)$, $\sum q_i^2=628$), allowing arbitrary extra primes
from $S=\{2,3,5\}$: only the $6$ and $24$ permutations survive.
\end{enumerate}

\subsection{Series reconstruction and rank certificates}
We reconstruct $[s^0,\ldots,s^{84}]X(s)$ via Perk's quadratic equations
\cite{P,O} over the field of $q_*=1\,000\,000\,007$ elements. Write
$u=s^2$, $L=m+n$ for $m\ge n\ge0$, and $C(m,n)=s^L H_{mn}$,
$C^*(m,n)=T_{mn}$ for the high-temperature and dual correlations. With
$P=86$, retain $T$ modulo $u^P$ and $H$ modulo $u^{P-L}$. Let
$c_j=4^{-j}\binom{2j}{j}$ and $d_j=-c_j/(2j-1)$. The diagonal data
$H_{kk},T_{kk}$ are the leading $k$-row Toeplitz determinants with
entries at offset $l=i-j$ given by the binomial expansions of
\cite[eq.~(4.8)]{O}, with $u^{i-j+1}$ removed from each high-temperature
entry. For $L=2k+1$, writing $T_{k+1,k}=A-u^LBH_{k+1,k}$ gives a
quadratic equation for $H_{k+1,k}$ solved by Newton iteration; for
$m-n\ge2$, eqs.~(4.3)--(4.4) of \cite{O} advance by increasing $L$ and
$m-n$ with exact divisions by $u^L$. The script verifies zero remainders
and shortest-path values $H_{mn}(0)=2^{-L}\binom{L}{n}$ at all $1\,849$
sites, checks the last input coefficient
\[
 a_{84}\equiv
 \frac{25943994335993641075091673}{604462909807314587353088}
 \equiv 201576669\pmod{q_*},
\]
and checks the first ten coefficients in $v=\tanh(J_{\rm Ising}\beta_{\rm phys})$.

For total degree $d$, order $r$, and coefficient degree $b$, forming all
columns $z^i\prod_{j=0}^r(D^jY)^{e_j}$ ($0\le i\le b$, $\sum e_j\le d$)
over the $85-r$ ordinary coefficients modulo $q_*$ yields full rank in
all five finite test spaces, including the cubic frontier $(3,3,1)$:
\begin{center}
\begin{tabular}{@{}cccrr@{}}
\toprule
$d$ & $r$ & $b$ & Rows & Rank / columns\\
\midrule
3 & 2 & 2 & 83 & $60/60$\\
4 & 2 & 1 & 83 & $70/70$\\
2 & 6 & 1 & 79 & $72/72$\\
2 & 9 & 0 & 76 & $66/66$\\
3 & 3 & 1 & 82 & $70/70$\\
\bottomrule
\end{tabular}
\end{center}
A nonzero minor modulo $q_*$ remains nonzero over $\Q$ and hence over $\C$.


\begin{thebibliography}{99}
\raggedright
\bibitem{B1}
A.~Bostan, S.~Boukraa, S.~Hassani, J.-M.~Maillard, J.-A.~Weil and
N.~Zenine, \emph{Globally nilpotent differential operators and the square
Ising model}, J. Phys. A: Math. Theor. \textbf{42} (2009), 125206.
\href{https://doi.org/10.1088/1751-8113/42/12/125206}{doi:10.1088/1751-8113/42/12/125206}.
\bibitem{B2}
A.~Bostan, S.~Boukraa, A.~J.~Guttmann, S.~Hassani, I.~Jensen,
J.-M.~Maillard and N.~Zenine, \emph{High order Fuchsian equations for
the square lattice Ising model: $\widetilde\chi^{(5)}$},
J. Phys. A: Math. Theor. \textbf{42} (2009), 275209.
\href{https://doi.org/10.1088/1751-8113/42/27/275209}{doi:10.1088/1751-8113/42/27/275209}.
\bibitem{H}
J.~Helminen, \emph{Boundary singularities and differential transcendence
of the high-temperature square-lattice Ising susceptibility}, preprint
with Lean 4 verification, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25652539}{doi:10.5281/zenodo.25652539}.
\bibitem{KW}
J.~Helminen, \emph{Kramers--Wannier differential independence, hyperbolic
nome boundaries, and non-cyclotomic singularities of the 2D Ising
susceptibility}, preprint (2026).
\bibitem{N1}
B.~Nickel, \emph{On the singularity structure of the 2D Ising model
susceptibility}, J. Phys. A: Math. Gen. \textbf{32} (1999), 3889--3906.
\href{https://doi.org/10.1088/0305-4470/32/21/303}{doi:10.1088/0305-4470/32/21/303}.
\bibitem{N2}
B.~Nickel, \emph{Addendum to \textquotedblleft On the singularity structure of the 2D
Ising model susceptibility\textquotedblright}, J. Phys. A: Math. Gen. \textbf{33}
(2000), 1693--1711.
\href{https://doi.org/10.1088/0305-4470/33/8/313}{doi:10.1088/0305-4470/33/8/313}.
\bibitem{O}
W.~P.~Orrick, B.~Nickel, A.~J.~Guttmann and J.~H.~H.~Perk,
\emph{The susceptibility of the square lattice Ising model: New
developments}, J. Stat. Phys. \textbf{102} (2001), 795--841.
\href{https://arxiv.org/abs/cond-mat/0103074}{arXiv:cond-mat/0103074}.
\bibitem{P}
J.~H.~H.~Perk, \emph{Quadratic identities for Ising model correlations},
Phys. Lett. A \textbf{79} (1980), 3--5.
\end{thebibliography}
\end{document}